\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Endpoint angles and the helix]{An endpoint angle test for the one-turn helix}
\begin{abstract}
Among unit-length spatial paths maximizing convex hull
volume, the cosine of the angle between either oriented
terminal tangent and the oriented endpoint chord is
bounded below by a universal positive constant and above
by $1/\sqrt3$. We bound the uniform distance to a helix
by a constant times the square root of the deficit in
either upper bound. In particular a single sharp angle
determines the entire path. The proof uses a projected
area estimate for limiting endpoint forces and a planar
estimate retaining the order of traversal.
\end{abstract}
\maketitle

\section{An endpoint criterion}
Use $M$ for the maximum of six times convex hull volume
over paths in $\R^3$ of length at most one. Let
$a=1/\sqrt3$, $b=\sqrt{2/3}$ and $r_*=b/(2\pi)$.
Our reference curve is
\[
 h(s)=(r_*\cos 2\pi s,r_*\sin 2\pi s,as),\quad 0\le s\le1 .
\]
It has unit speed and gives $M\ge 1/(3\sqrt3\pi)$
\cite{V}. The problem of determining $M$ is discussed
in \cite[II.4]{K}.

Let $\gamma$ be any maximizing path parametrized by
arclength, with $\gamma(0)=0$, $\gamma(1)=D$.
We use the conclusions of \cite{H}. The tangent $\tau$
has bounded variation, $D\ne0$, and for $z=D/|D|$ we have
\[
       x=\tau\cdot z>0,\qquad \int_0^1\tau\tau^t\,ds=I/3
\]
almost everywhere for the first assertion, also with
positive one-sided limits. Write $X$ for the orthogonal
projection of the path on $z^\perp$ and $y=|X'|$.
Then $X$ is a loop and
$\int x^2=a^2$, $\int y^2=b^2$. Put $S=\int y$,
$V=\int(y-S)^2$, and let $A,P$ be area and perimeter
of $K=\conv X([0,1])$.

\begin{theorem}\label{main}
There are absolute constants $c_0>0$ and $C<\infty$
such that, with $c$ either $\tau(0+)\cdot z$ or
$\tau(1-)\cdot z$,
\[
 c_0\le c\le a,\qquad
 \inf_Q\sup_{0\le s\le1}|\gamma(s)-Qh(s)|
                 \le C\sqrt{1-\sqrt3 c},
\]
where $Q$ ranges over Euclidean isometries including
reflections. Equality $c=a$ holds precisely for an
isometric copy of $h$ within this class.
\end{theorem}
The last statement does not assert that $h$ maximizes.
Together with the local result of \cite{L}, the theorem
excludes a whole interval of endpoint cosines below $a$
for nonhelical maximizers.

\section{Projecting the pressure}
Recall the sample construction of \cite{H}. Triangulate
the boundaries of convex hulls of increasingly fine finite
samples, including the endpoints, with extreme vertices.
A triangle of area $F$ gives mass $2F$ at each vertex
label paired with its outward unit normal $n$. Any weak
limit $\mu$ is supported on contacts and satisfies
\[
 \int_{\{1\}\times S^2} n\,d\mu=3M\tau(1-).
\]
The initial formula has opposite sign. We claim
\begin{equation}\label{area}
                          3Mc\le 2A.
\end{equation}
By reversal take the final endpoint. Use a continuous
cutoff between zero and one on labels, equal to one at
$1$ and supported in $[1-\rho,1]$, $0<\rho<1$.
All selected vertices project within distance $\rho$
of zero. Integrate the cutoff times $(n\cdot z)_+$.
The upper triangles project to triangles with disjoint
interiors in $K$. Each contributes at most twice its
projected area if only one vertex is selected.

For the others, the edge between two selected vertices
lies in the disk of radius $\rho$. The part with
barycentric coordinate at the opposite vertex at most
$\rho$ lies in the disk of radius $2\rho$, since the
diameter is at most one. Its fraction of the projected
area is $1-(1-\rho)^2\ge\rho$. Thus all the exceptional
triangles together project to area at most $4\pi\rho$.
The cutoff integral is at most $2A+16\pi\rho$. Take
the weak limit and then let $\rho$ decrease to zero.
Support at $D$ implies $n\cdot z\ge0$ there, proving
\eqref{area}.

The perimeter satisfies $P\le S$. Indeed the total
variation of each scalar projection of the loop is
at least twice its width, and integration over directions
gives the inequality by Cauchy's perimeter formula.
Now $S^2+V=b^2$ gives the identity
\begin{align*}
 1-\sqrt3 c
   &=\tfrac32 V+\tfrac32(S^2-4\pi A)\\
   &\quad +3\pi(2A-3Mc)+(3\sqrt3\pi M-1)\sqrt3 c .
\end{align*}
All terms are nonnegative by \eqref{area}, planar
isoperimetry and the reference example. This proves
the upper bound.

\section{Uniform positivity}
Suppose a sequence of terminal cosines tends to zero.
After extraction the anchored paths converge uniformly
to a maximizing path. Indeed the limit is $1$-Lipschitz
and has length one by volume continuity and dilation,
so still has unit speed almost everywhere. The chord
directions converge. Take simultaneous weak limits of
the pressure measures $\mu_j$ and their restrictions
to the terminal label. Total masses are bounded by the
surface area bound in \cite{H}. The first limit $\mu$
is again a sample limit for the limiting curve in the
sense required for the contact calculation. More
precisely one can choose a diagonal sequence of sample
measures within $1/j$ in a metric for weak convergence
to $\mu_j$, with mesh at most $1/j$. The labelled
vertices converge uniformly to their prescribed curve
locations and the hulls converge. These are the only
convergence conditions used in the radial projection
calculation of \cite[Lemma on endpoint positivity]{H}.

The second limit $\nu$ is dominated by $\mu$, supported
at label $1$, with vector integral of norm $3M$ and
scalar product zero with $z$. Thus it is concentrated
on normals perpendicular to $D$. For clarity, on this
set the terminal part of $\mu$ comes from at most two
triangular facets through $[0,D]$. Indeed in radial
projection from an interior ball centre, a contact
face containing this chord and of dimension one accounts
for a null set of rays. The planar facets correspond
to boundary segments through zero in $K$, and each
has just three contact labels by \cite{H}. Integrating
six times the terminal barycentric weight on the facet
gives twice its area. This reasoning applies to the
perpendicular part alone even when other contacts occur.

Write $U_1,U_2$ for the corresponding area vectors with
this factor two, using zero for a missing facet.
Each of $U_1,U_2,U_1+U_2$ has norm at most $1/6$.
Indeed each norm is $|D\times(\gamma(v)-\gamma(u))|$
for suitable $u\le v$, using opposite edge orientations
for the sum when both occur. For $l=v-u$ the centred
difference $\gamma(v)-\gamma(u)-lD$ has norm at most
$\sqrt{l(1-l)/3}$ by isotropy applied to the operator
$f\mapsto\int f\tau$, and $|D|\le1/\sqrt3$.
The vector integral of $\nu$ is in the convex hull of
these three vectors and zero by domination. This
contradicts $3M\ge1/(\sqrt3\pi)>1/6$. Reversal gives
the same uniform lower bound at the other end.

\section{Controlling the full traversal}
Set $\epsilon=1-\sqrt3 c$. We can suppose $\epsilon$
is sufficiently small since both paths have diameter
at most one. The identity above gives
\[
 V=O(\epsilon),\quad S=b+O(\epsilon),\quad
 S-P=O(\epsilon),\quad P^2-4\pi A=O(\epsilon).
\]
In particular $\int(y-b)^2=V+(S-b)^2\le2V$.
Since $x\ge0$ and $(x-a)(x+a)=-(y-b)(y+b)$,
$|x-a|\le 2|y-b|/a$. Integration gives
$\gamma(s)\cdot z=as+O(\sqrt\epsilon)$ uniformly.

Identify the horizontal plane with $\mathbb C$.
Parametrize $\partial K$ positively on $[0,2\pi]$
at speed $r=P/(2\pi)$, with complex Fourier coefficients
$d_m$. Parseval and the oriented area formula give
\[
 r^2=\sum m^2|d_m|^2,\qquad A/\pi=\sum m|d_m|^2.
\]
These identities apply to the Lipschitz parametrization
by $L^2$ convergence of Fourier sums and their derivatives.
Consequently $\sum_{m\ne0,1}m^2|d_m|^2=O(\epsilon)$
since $m^2\le2m(m-1)$ there. Cauchy--Schwarz gives an
absolutely summable tail of size $O(\sqrt\epsilon)$
and $|d_1|=r_*+O(\epsilon)$. Thus about $d_0$ the hull
lies between disks of radii $r_*\pm O(\sqrt\epsilon)$,
by comparison of support functions.

\begin{lemma}
For every $q$ on the projected loop,
$\operatorname{dist}(q,\partial K)\le
\tfrac12\sqrt{S^2-P^2}$.
\end{lemma}
\begin{proof}
Take $q$ interior and approximate $K$ by hulls of
finite samples containing $q$ in their interiors.
For one polygon of perimeter $p$ let $d$ be the distance
from $q$ to its boundary. The loop has length at least
the shortest tour of its vertices and $q$. In a shortest
tour the hull vertices can be taken in cyclic order.
For points in general position a crossing shortens by
uncrossing and a simple polygon meets its hull vertices
in cyclic order by separation in a disk. Perturb $q$
within the interior to avoid collinearities and pass to
the limit using continuity of the finite minimum.
Inserting $q$ into an edge of length $l$ costs at least
$\sqrt{l^2+4d^2}-l$, by reflection across the line of
the edge since the disk of radius $d$ fits in the polygon.
This is decreasing in $l\le p$, so $S\ge\sqrt{p^2+4d^2}$.
Perimeters and distances converge by uniform convergence
of support functions, proving the lemma.
\end{proof}

It follows that $|X(s)-d_0|=r_*+O(\sqrt\epsilon)$
everywhere. Choose a continuous lift $\theta$ of the
polar angle about $d_0$. On each interval $I$,
\[
 \int_I|\theta'|\le\frac{\int_I y}{r_*-O(\sqrt\epsilon)}
                         \le 2\pi |I|+O(\sqrt\epsilon).
\]
The loop winds once in absolute value. Indeed every
direction has a point of the loop projecting, relative
to $d_0$, to at least $r_*-O(\sqrt\epsilon)$, hence
the angles are $o(1)$-dense as $\epsilon\to0$.
Zero winding would require variation at least twice
the range, hence at least $4\pi-o(1)$. Higher absolute
windings also contradict the bound. For $\epsilon=0$
all angles are attained and the same argument applies.
Reflect if necessary to get positive winding. Applying
the interval estimate on $[0,s]$ and $[s,1]$ gives
$\theta(s)=\theta(0)+2\pi s+O(\sqrt\epsilon)$.
Combining the radial, angular and height bounds proves
Theorem~\ref{main}.

\begin{corollary}
Assuming the Hausdorff local theorem of \cite{L}, there
is an absolute $\eta>0$ such that every maximizing path
other than an isometric copy of $h$ has both cosines
at most $a-\eta$.
\end{corollary}
\begin{proof}
Uniform proximity implies proximity of the images in
Hausdorff distance. In the neighborhood of \cite{L},
maximality forces zero distance to the isometry orbit,
which is closed. The path is injective by \cite{H} and
traverses its image at unit speed, determining it up
to reversal, itself realized by an isometry of the helix.
\end{proof}

\texttt{Item20TangentGap.lean} checks the deficit algebra,
scalar bounds for the two facet contributions and speed
estimates. The pressure, compactness and geometric
arguments remain written proofs.

\end{document}